\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsthm}
\usepackage{graphicx}
\usepackage[
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Asymptotic Completeness for Low-Energy Compton Scattering with Recoil and No Infrared Cutoff},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\FF}{\mathcal{F}}
\newcommand{\SSS}{\mathcal{S}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rad}{\mathrm{rad}}
\newcommand{\virt}{\mathrm{virt}}
\newcommand{\extra}{\mathrm{extra}}

\begin{document}

\title{Asymptotic Completeness for Low-Energy Compton Scattering with Recoil and No Infrared Cutoff}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 31 December 2026}

\begin{abstract}
We prove asymptotic completeness in a low-energy spectral window for one spinless nonrelativistic electron coupled to the massless quantized radiation field in three dimensions. The model is translation invariant, with a sharp ultraviolet cutoff and no infrared cutoff. For every sufficiently small positive coupling, the incoming and outgoing Chen--Fr\"ohlich--Pizzo dressed electron packets with free radiation each span the full window after spectral projection. Compact electron momentum supports may approach zero at fixed coupling. The comparison retains recoil without a bound on the total bare photon number. At a late preparation time we bound the occupation of a radial strip in each frequency band, leaving photons farther ahead unrestricted. A two-list normal-ordering estimate controls their future coupling. A momentum derivative of the hard ground vector cancels the kinetic velocity fluctuation, making the errors summable over successively softer bands. We recover the prescribed scalar phase and simultaneous removal of the infrared cutoff. For each fixed state in the window, the residual photon-number distribution after removal of both clouds is tight at late times.
\end{abstract}

\maketitle

\section{Introduction and Main Result}
\label{sec:intro}

In quantum electrodynamics, a moving charged particle interacts with arbitrarily soft massless photons and therefore cannot propagate as a bare Fock excitation. Instead, it travels surrounded by a coherent soft-photon cloud whose mean bare photon number diverges logarithmically at zero frequency, precluding a Fock ground state in charged fibers of nonzero group velocity~\cite{HH} (in contrast to models with a positive photon mass or an infrared-renormalized fiber shift~\cite{HS}). Within this Bloch--Nordsieck infraparticle paradigm, Chen, Fr\"ohlich, and Pizzo~\cite{CFP1,CFP2} constructed outgoing and incoming scattering states for nonrelativistic QED by dressing sharp-cutoff fiber ground states with velocity-dependent coherent radiation clouds and a Dollard-type scalar phase, removing the infrared cutoff simultaneously with the large-time limit (see also~\cite{FP} for mass-shell regularity,~\cite{GZ} for asymptotic electromagnetic fields, and~\cite{BDG,D} for related scalar-field and Faddeev--Kulish analyses).

The inverse problem is whether these packets and free radiation exhaust a full low-energy window. For Compton scattering with a fixed infrared cutoff $\sigma>0$ and scalar radiation, Fr\"ohlich, Griesemer, and Schlein~\cite{FGS} (Sec.~9, Lemma~29, Theorem~30, and Sec.~10) used a spectral induction that lowers the energy by $\sigma/2$ per emitted boson; their Sec.~10 poses the cutoff-removal problem. The induction step shrinks to zero with $\sigma$. For the massless spin-boson model, De Roeck, Griesemer, and Kupiainen~\cite{DRGK} controlled an inverse identification and its range via contracting identifications, but in a finite-dimensional matter system without kinetic recoil. For Rayleigh scattering in the massless Nelson model, Griesemer and Ku{\ss}maul~\cite{GK} combined a photon-count criterion with minimal escape velocity and a spectral hypothesis for confined matter below ionization. In classical Lorentz--Maxwell scattering, Germain~\cite{G} isolated the varying source by subtracting the instantaneous comoving field, yet classical field energy and the quantum Fock norm weight low frequencies differently.

Here we establish the range statement for a recoiling electron and transverse radiation by comparing time evolution on successive frequency bands. The Supplemental Material (SM)~\cite{SM} gives the complete estimates.

\subsection{Model and Fiber Decomposition}
\label{sec:model}

We consider a single spinless nonrelativistic electron in three-dimensional vacuum with no external potential and no fixed nucleus, in units $\hbar=c=m=1$. The state space is
\begin{equation}
\label{eq:hilbert}
\HH = L^2(\R^3_x)\otimes \FF_s\!\big(L^2(\R^3_k;\C^2)\big),
\end{equation}
where $\FF_s$ is the symmetric Fock space for two transverse photon polarizations. In the Coulomb gauge, with massless dispersion $|k|$, sharp ultraviolet cutoff $\Lambda=1$, and no infrared cutoff, the Pauli--Fierz Hamiltonian is
\begin{equation}
\label{eq:H}
H_\alpha = \tfrac{1}{2}\big(-i\nabla_x + \sqrt{\alpha}\,A(x)\big)^2 + d\Gamma(|k|),
\end{equation}
with quantized vector potential
\begin{equation}
\label{eq:A}
\begin{aligned}
 A(x) &= \sum_{\lambda=1}^2\int_{|k|<1}\frac{d^3k}{\sqrt{|k|}}\,\big[
 \varepsilon_\lambda(k)e^{-ik\cdot x}a^\dagger_\lambda(k)\\
 &\hspace{78pt}+\overline{\varepsilon_\lambda(k)}e^{ik\cdot x}a_\lambda(k)\big].
\end{aligned}
\end{equation}
Here $\varepsilon_\lambda(k)$ ($\lambda=1,2$) are orthonormal transverse polarization vectors ($k\cdot\varepsilon_\lambda(k)=0$), and $a^\dagger_\lambda,a_\lambda$ (equivalently written $a^*,a$ when smeared) are the canonical creation and annihilation distributions. Set $g=\sqrt{\alpha}$, $r=|k|$, $n=k/r$, $H_f=d\Gamma(|k|)$, $P_f=d\Gamma(k)$, and $W(f)=\exp(a^*(f)-a(f))$. By a one-body unitary change of polarization frame, we may work with real transverse frames $\varepsilon_\lambda(n)$ constant along rays $n\in S^2$.

Translation invariance allows fiber decomposition in the total momentum $P$: after applying the unitary transformation $e^{ix\cdot P_f}$ and Fourier transforming $x\mapsto P$, the Hamiltonian acts fiberwise as
\begin{equation}
\label{eq:HP}
H_\alpha(P) = \tfrac{1}{2}\big(P - P_f + gA(0)\big)^2 + H_f.
\end{equation}
Dropping $P_f$ yields the quadratic fiber of the electric dipole approximation. In the full fiber~\eqref{eq:HP}, the $P_f^2/2$ term produces pair recoil and $-P_f\cdot gA(0)$ generates a spectator-momentum-dependent current that changes photon number .

Denote the bottom of the fiber spectrum by $E_\alpha(P)=\inf\sigma(H_\alpha(P))$, the global spectral infimum by $E_*=\inf\sigma(H_\alpha)$, and the spectral projection onto the low-energy window of width $\delta>0$ by
\begin{equation}
\label{eq:Qdelta}
Q_\delta = \one_{[E_*,E_*+\delta)}(H_\alpha).
\end{equation}

\subsection{The CFP Scattering Channels}
\label{sec:channels}

To define the charged scattering channels following Chen, Fr\"ohlich, and Pizzo~\cite{CFP1} [Sec.~III.2, Eqs.~(III.25)--(III.30), and Sec.~VI.1, Eqs.~(VI.11)--(VI.17)], introduce the sharp infrared-cutoff Hamiltonian $H_\alpha^\sigma$ obtained from~\eqref{eq:H}--\eqref{eq:A} by restricting the interaction integral in $A(x)$ to $\sigma<|k|<1$ while retaining all free photon modes $|k|>0$ in $d\Gamma(|k|)$. Let $E_\alpha^\sigma(P)=\inf\sigma(H_\alpha^\sigma(P))$ and let $\psi_\alpha^\sigma(P)$ be the normalized fiber ground state of $H_\alpha^\sigma(P)$ in the real gauge of~\cite{CFP1,CFP2}.

Take any momentum wave packet $h\in C_c^1(\{P\in\R^3: 0<|P|<1/3\})$, where the compact support $\supp h$ is permitted to lie arbitrarily close to $P=0$, and fix any cloud cutoff $0<\kappa\le 1$. For $|t|$ large, introduce the simultaneous infrared cutoff $\sigma_t=|t|^{-\beta}$ ($\beta>1$) and partition $\supp h$ into cubic cells $\Gamma_i(t)$ of side length $\asymp |t|^{-\epsilon}$ ($\epsilon>0$) centered at $p_i$, writing $h_i=h\one_{\Gamma_i(t)}$ and $a_i=\nabla E_\alpha^{\sigma_t}(p_i)$. In mixed coordinates $(x,k)$ obtained by Fourier transforming the total momentum $P\mapsto x$ after $e^{ix\cdot P_f}$, a freely evolved laboratory radiation profile $b(k)$ appears as $b_{t,x}(k)=e^{ik\cdot x-irt}b(k)$ (retaining the distinction between fiber Weyl shifts and laboratory Weyl operators~\cite{CFP1}; see SM~Secs.~8--9). For each cell, define the real coherent cloud profile on $\sigma_t<|k|<\kappa$ by
\begin{equation}
\label{eq:Cprof}
C_{\sigma_t,\kappa}(a_i;k) = \one_{\sigma_t<|k|<\kappa}\,
\frac{g\,\varepsilon(k)\cdot a_i}{|k|^{3/2}(1-n\cdot a_i)}
\end{equation}
(in three-dimensional momentum measure $d^3k$, summed over polarizations), and let $\gamma_{\sigma_t,t}(a_i,\nabla E_\alpha^{\sigma_t}(P))$ denote the Dollard-type scalar phase of~\cite{CFP1} [Eq.~(III.27)]. Combining the dressed electron packet~\cite{CFP1} [Eq.~(III.29)] with an arbitrary free-radiation Weyl excitation~\cite{CFP1} [Eq.~(VI.15)] having smooth transverse test function $f\in C_c^\infty(\R^3\setminus\{0\};\C^2)$, the approximating outgoing state at time $t>0$ is
\begin{equation}
\label{eq:CFPpacket}
\Psi^{\mathrm{CFP}}_t = e^{itH_\alpha}\sum_i W(f_{t,x})W\big((C_{\sigma_t,\kappa}(a_i))_{t,x}\big)\Phi_{i,t},
\end{equation}
where $\Phi_{i,t}$ has total-momentum fiber representation
\begin{equation}
\label{eq:CFPfiber}
\Phi_{i,t}(P) = h_i(P)\,e^{i\gamma_{\sigma_t,t}(a_i,\nabla E_\alpha^{\sigma_t}(P))-itE_\alpha^{\sigma_t}(P)}\psi_\alpha^{\sigma_t}(P).
\end{equation}
As $t\to+\infty$ with $\sigma_t=t^{-\beta}$ and cell size $t^{-\epsilon}$ removed in the same simultaneous limit, each existing strong limit $\lim_{t\to+\infty}\Psi^{\mathrm{CFP}}_t$ defines an outgoing scattering state. Let $\SSS_+\subset\HH$ be the closed linear span of all such norm limits and their space-time translations, ranging over all $h\in C_c^1(\{0<|P|<1/3\})$, $0<\kappa\le 1$, smooth compactly supported transverse $f$ away from $k=0$, and all admissible CFP partition and scaling parameters $(\epsilon,\beta,\theta)$, where $0<\theta<1$ sets the upper radial endpoint $\tau^{-\theta}$ in the phase integral. Define $\SSS_-$ by the time-reversed ($t\to-\infty$) prescription, equivalently $\SSS_-=\Theta\SSS_+$ under the spinless time-reversal antiunitary $\Theta$ described in Sec.~\ref{sec:closing}.

\subsection{Main Theorem and Scale Ordering}
\label{sec:theorem}

\begin{theorem}[Low-Energy Asymptotic Completeness]
\label{thm:main}
For the spinless, translation-invariant Hamiltonian $H_\alpha$ in~\eqref{eq:H}--\eqref{eq:A} with sharp ultraviolet cutoff $\Lambda=1$ and no infrared cutoff, there exists $\alpha_0>0$ such that for every $0<\alpha<\alpha_0$ there exists $\delta=\delta(\alpha)>0$ satisfying
\begin{equation}
\label{eq:AC}
Q_\delta\HH = \overline{Q_\delta\SSS_+} = \overline{Q_\delta\SSS_-}.
\end{equation}
\end{theorem}

\begin{remark}[Full window, photon numbers, and single parameter choice]
\label{rem:quantifiers}
Because $\SSS_\pm$ is closed and invariant under the full time-translation group $e^{-itH_\alpha}$ ($t\in\R$), its orthogonal projection commutes with $Q_\delta$; thus $Q_\delta\SSS_\pm=\overline{Q_\delta\SSS_\pm}$ and~\eqref{eq:AC} is equivalent to $Q_\delta\HH\subset\SSS_\pm$. Theorem~\ref{thm:main} covers the \emph{entire} spectral window $[E_*,E_*+\delta)$, accommodating arbitrary photon-number distributions compatible with $\HH$, including states with arbitrarily many arbitrarily soft photons; no total photon-number bound is required on the orbit. Moreover, one fixed sufficiently small cloud threshold $\kappa>0$ and admissible CFP exponents $(\epsilon,\beta)$ suffice to exhaust $Q_\delta\HH$.
\end{remark}

\begin{remark}[Strict order of limits and constants]
\label{rem:order}
The parameters are fixed in the strict hierarchy
\begin{equation}
\label{eq:hierarchy}
e \;\longrightarrow\; R_0 \;\longrightarrow\; \alpha_0 \;\longrightarrow\; \delta(\alpha) \;\longrightarrow\; u(\Psi),
\end{equation}
where $e$ is a fixed small absolute energy ceiling ensuring localization inside the small-momentum mass-shell ball of~\cite{FP}, $R_0$ is the top dyadic frequency scale, $\alpha_0$ bounds $\alpha=g^2$ with $Cg^2+\delta\ll R_0$, and $u(\Psi)$ is a state-dependent late preparation time. All uniform constants in the main distance estimate~\eqref{eq:dist_final} are independent of $u(\Psi)$ and independent of how closely the compact momentum supports $K\subset\{0<|P|<1/3\}$ of dense channel data approach $P=0$.
\end{remark}

\section{Structural Obstructions and Proof Strategy}
\label{sec:strategy}

\subsection{Why Tight Photon Numbers Do Not Imply Completeness}
\label{sec:obstruction}

A natural strategy for inverse scattering in massless models is to strip away the virtual and outgoing coherent clouds, establish tightness of the residual photon-number distribution, and verify convergence of all fixed-threshold asymptotic detectors (cf.\ the count criterion in~\cite{GK}, which is there paired with minimal escape velocity and a spectral assumption). However, in the translation-invariant massless setting without a lower frequency gap, tightness of the photon number and convergence of all fixed-threshold detectors do \emph{not} imply norm convergence of the extracted radiation data (SM~Sec.~1).

To see this obstruction explicitly, choose a normalized smooth transverse one-photon packet $u$ supported in $1<r<2$, and consider the shrinking-frequency family
\begin{equation}
\label{eq:counterex}
u_t(k) = t^{3b/2}u(t^b k), \qquad 0<b<1.
\end{equation}
The state $a^*(u_t)\Omega$ has bare photon number identically $1$, energy at most $2t^{-b}\to 0$, and vacuum restriction above every fixed positive frequency threshold for all sufficiently large $t$. Even its freely propagated counterpart is asymptotically outgoing: with $y=i\nabla_k$, one has $\|(y/t-n)e^{-irt}u_t\|=O(t^{b-1})\to 0$. Yet $a^*(u_t)\Omega$ converges weakly to $0$ as $t\to\infty$ and admits no norm-convergent subsequence. Tensoring with an electron packet or a coherent comparison family and undoing the corresponding unitaries preserves this complete loss of a unit of probability in weak extraction. (This tests the logical inference rather than representing a fixed free orbit; the free Schr\"odinger defect of $u_t$ is $b\|(3/2+k\cdot\nabla)u\|/t$, whose time integral diverges.)

We use a forward comparison in norm, uniform over the late prepared data.

\subsection{Full-Window Projection Reduction}
\label{sec:projection}

Rather than attempting to extract an asymptotic radiation state directly from an arbitrary vector in $Q_\delta\HH$, we exploit the invariance of $S\equiv\SSS_+$ under the full time-translation group $e^{-itH_\alpha}$ ($t\in\R$). Let $P_S$ denote the orthogonal projection onto the closed subspace $S$. Because $e^{-itH_\alpha}S=S$ for all $t\in\R$, $P_S$ commutes with $e^{-itH_\alpha}$ and therefore with $Q_\delta=\one_{[E_*,E_*+\delta)}(H_\alpha)$.

Suppose there exists a single constant $b<1$ (we obtain $b<1/2$) such that for every unit vector $\Psi$ in a dense subset of $Q_\delta\HH$, there is some arbitrarily late preparation time $u=u(\Psi)>0$ satisfying (SM~Sec.~2, Eq.~(1))
\begin{equation}
\label{eq:dist_target}
\dist\!\big(e^{-iuH_\alpha}\Psi,\,S\big) \le b < 1.
\end{equation}
By unitarity and time-translation invariance of $S$, the left-hand side equals $\|(1-P_S)e^{-iuH_\alpha}\Psi\|=\|(1-P_S)\Psi\|=\dist(\Psi,S)$, which is independent of $u$. If $Q_\delta\HH\cap S^\perp$ contained a unit vector $\Phi$, approximating $\Phi$ in norm by unit vectors $\Psi_n$ from the dense class would yield
\begin{equation}
1 = \dist(\Phi,S) = \lim_{n\to\infty}\dist(\Psi_n,S) \le b < 1,
\end{equation}
a contradiction. Thus $Q_\delta\HH\cap S^\perp=\{0\}$, so $Q_\delta\HH=Q_\delta S=\overline{Q_\delta\SSS_+}$. The incoming identity follows immediately by spinless time reversal.

\subsection{Proof Roadmap}
\label{sec:roadmap}

Our construction tracks $e^{-itH_\alpha}e^{-iuH_\alpha}\Psi$ forward in $t$ through dyadic frequency scales $R_m=2^{-m}R_0$ ($m\ge 0$), progressively transferring each frequency band from the unsplit radiation space into a separated virtual-cloud plus outgoing-radiation description. Table~\ref{tab:roadmap} summarizes the five stages of the proof, their core technical estimates, and exact locators in the Supplemental Material.

\begin{table*}[t]
\caption{\label{tab:roadmap}Structure of the proof of Theorem~\ref{thm:main}, key quantitative mechanisms, and locators in the Supplemental Material (Secs.~1--11, Eqs.~(1)--(38)). Here $R=R_j=2^{-j}R_0$ is the active dyadic scale on the time block $t\in[T_j,T_{j+1}]$.}
\begin{ruledtabular}
\begin{tabular}{p{3.0cm}p{8.2cm}p{5.2cm}}
Stage & Mechanism and quantitative estimate & Proof location and inputs \\
\hline
1. Preparation at late time $u(\Psi)$ &
Isometric embedding into smooth dyadic copies (leaving UV edge $\Lambda=1$ unsplit). A Sylvester formula and a capped-generator contour shift give a near-strip amplitude $O(R_m^{-0.004})$ and rapid left tail ($s<-dT_m$). Capping only $s\le S_m$ at $L_m=R_m^{-0.04}$ costs $O(R_0^{0.016})$; top vacuum projection costs $O(\sqrt{(E_*+\delta)/R_0})$. Distant photons ($s>S_m$) remain uncapped. &
SM Secs.~2--3.1, Eqs.~(1)--(9). \\[4pt]
2. Static smooth-copy fibers &
The recoil and form bounds transfer sharp gap~\cite{CFP2} to $H_j(p)$ (gap $c'R$). Contour derivatives, semiconcavity, and bounded Hessian~\cite{FP} yield $\|\nabla v_j\|\le CR^{-2/3}$ and $\|\partial_i\psi_j\|+\|V_j\partial_i\psi_j\|\le CR^{-5/6}$. Opening band $j$ matches $\psi_j\otimes W(-c_j)\Omega$ to $O(R^{1/6})$ and energy to $O(R^{4/3})$. &
SM~Sec.~4, Eqs.~(10)--(14); uses sharp gap~\cite{CFP2} and dispersion~\cite{FP}. \\[4pt]
3. Ordered rotations and two-list estimate &
Momentum-conserving ordered shifts $U_{[a,b)}$ with smooth guards and reference orbit $\eta_j(t)=U_{[j,l)}^*e^{-itD_j}U_{[0,l)}\xi$ ($R_l\le R^{1.08}$). Squaring a degree-$d$ scaled kernel splits contractions $Z$ from two independent annihilation lists; diagonal integration by parts kills $s>S_m$ tails, charging only $C_d A\prod_i (r_i^0)^{-0.02}$ with no total photon-number bound. &
SM Sec.~5, Eqs.~(15)--(20). \\[4pt]
4. Velocity correction, merge, and scale jumps &
Conjugating $D_j$ through $U_{[j,l)}$ cancels $-d_{\ge j}$ up to $\|\rho\|\le CR^{1.05}$, $\|A\rho\|\le CR^{1.89}$. Bundle corrector $X_j=\psi_j\eta_j+\sum_i(\partial_i\psi_j)A_i\eta_j$ cancels $(V_j-v_j)\psi_j\cdot A\eta_j$, yielding $\|(K_j-i\partial_t)X_j\|\le CR^{1.04}$ over $O(R^{-1.01})$. Contracting row $M_j(t)$ merges hard bands to $O(R^N)$; single-shell recombination gives jumps $O(R^{0.04})$ and limit $Y\approx \Omega_*\otimes\xi$. &
SM~Secs.~6--8, Eqs.~(21)--(29); replaces spectral induction of~\cite{FGS} by summable blocks; recoil row contraction cf.~\cite{DRGK}. \\[4pt]
5. Channel identification and diagnostic &
Relative limit $\mathcal{L}_l^*U_{[0,l)}\xi\to\zeta$ reduces to fixed dense data via contractions. Bounded-overlap $\ell^2$ freezing, Weyl exchange canceling $\vartheta(a_i)$, hard merge, and low-speed $K\subset K'$ refinement recover~\eqref{eq:CFPpacket}--\eqref{eq:CFPfiber} and bound $\dist\le b<1/2$. Independent two-cloud unitary $\mathcal{B}_t(x)$ gives tight number laws for each fixed state in $Q_\delta\HH$. &
SM~Secs.~9--11, Eqs.~(30)--(38); refines~\cite{CFP1} [Eq.~(III.15), App.~A.2 (A.5)]; cf.~\cite{BDG,D}. \\
\end{tabular}
\end{ruledtabular}
\end{table*}

\section{Frequency Copies, the Radial Strip, and Late-Time Preparation}
\label{sec:prep}

\subsection{Energy Localization and Smooth Dyadic Copies}
\label{sec:copies}

Absorb the radial Jacobian $r$ from $d^3k=r^2dr\,dn$ into photon wave functions so that the one-photon space is $L^2(\R_+\times S^2,dr\,dn;\C^2)$, with radial measure $dk\equiv dr\,dn$ and polarization summation implicit. In these coordinates the coupling vector is $G(k)=g\sqrt{r}\,\varepsilon(n)$ for $r<1$ (zero for $r\ge 1$), and the velocity operator on fiber $P$ is $V(P)=P-P_f+\phi(G)$, with $\phi(G)=a^*(G)+a(G)$. Since $H_\alpha\ge 0$ and the bare vacuum at $P=0$ gives $E_*\le Cg^2$, taking expectations of $V,P_f,\phi(G)$ on minimizing sequences shows that any fiber with ground energy at most $e$ satisfies (SM~Sec.~2, Eq.~(2))
\begin{equation}
\label{eq:Pbound}
|P| \le \sqrt{2e} + e + Cg\sqrt{e}.
\end{equation}
We fix a small ceiling $e$ so that~\eqref{eq:Pbound} confines all active momenta strictly inside the innermost small ball within $\{|p|<1/3\}$ where the mass-shell bounds of~\cite{CFP1,CFP2,FP} apply.

Fix a top scale $R_0\ll 1$ and define dyadic scales $R_m=2^{-m}R_0$ ($m\ge 0$). Choose smooth real functions $b_*,b_m$ on $(0,\infty)$ with $b_*^2+\sum_{m\ge 0}b_m^2=1$, such that $b_*=1$ for $r\ge 2R_0$, $b_*=0$ for $r\le R_0$, and $\supp b_m\subset[R_m/2,2R_m]$ with uniformly bounded rescaled derivatives $|\partial_r^a b_m|\le C_a R_m^{-a}$. The one-body isometry $f\mapsto(b_*f,(b_m f)_{m\ge 0})$ embeds the physical photon space into a direct sum of independent Fock copies supported on $(R_0/2,\infty)$ (the top copy) and $(R_m/4,4R_m)$ ($m\ge 0$), carrying couplings $G_*=b_*G$ and $G_m=b_m G$. Physically, this adjoins uncoupled orthogonal photon multiplicities; in laboratory coordinates the enlarged Hamiltonian is
\begin{equation}
H^b = H_\alpha\otimes 1 + 1\otimes H_{\extra},
\end{equation}
and the adjoint of the embedding (projection onto the auxiliary vacuum) is a contraction intertwining $e^{-itH^b}$ and $e^{-itH_\alpha}$. Crucially, the top copy---which contains the sharp ultraviolet discontinuity at $r=1$---is never split in position and never differentiated in $r$.

\subsection{Radial Strip Geometry and Incoming Bounds}
\label{sec:strip}

For each finite band $m\ge 0$, extend functions by zero to $\R$ and apply the radial Fourier transform $\widehat{f}(s)=(2\pi)^{-1/2}\int e^{irs}f(r)\,dr$. The conjugate variable $s=i\partial_r$ measures the photon's radial position ahead of the electron (since $k\cdot x$ is removed in total-momentum fibers). Define three deliberately separated polynomial scales (SM~Sec.~2, Eq.~(3)):
\begin{equation}
\label{eq:scales}
T_m = R_m^{-1.01}, \qquad S_m = R_m^{-1.004}, \qquad L_m = R_m^{-0.04}.
\end{equation}
Here $T_m$ is the time scale of band $m$, $S_m$ is the width of its near radial strip ahead of the electron, and $L_m$ is the occupation cap imposed \emph{solely} within $s\le S_m$. We say an error is \emph{rapid} at scale $R$ if it is $O(R^M)$ for any prescribed finite $M$; only finitely many derivative and tail orders are ever invoked, so no preparation time uniform in $M$ is needed.

To understand the physics of the radial strip, consider a dense class of normalized inputs $\Psi=f(H_\alpha)\varphi/\|f(H_\alpha)\varphi\|$ with $f\in C_c^\infty$ supported below $E_*+\delta$ and $\varphi$ a finite-photon smooth vector supported away from $r=0$. Write $\Psi_u=e^{-iuH_\alpha}\Psi$ and $F_m(r,u)=a_m(r)e^{-iuH_\alpha}\Psi$ (with direction and spectator variables included in the norm). Commuting $a_m(r)$ through~\eqref{eq:HP} and using transversality $k\cdot G_m=0$ yields the exact pull-through evolution equation (SM~Sec.~3, Eq.~(5))
\begin{equation}
\label{eq:pullthrough}
(i\partial_u - B)F_m = G_m\cdot V(P)\Psi_u, \qquad B = H_\alpha(P-rn)+r.
\end{equation}
Because $G_m$ has radial $L^2$ norm $O(R_m)$, the source injects photons at rate $O(R_m)$ in amplitude. Whether those photons accumulate in the near strip $s<S_m$ depends on the spectator energy $H_\alpha(P-rn)$. Introduce a smooth spectral cutoff $\zeta(H_\alpha(P-rn))$ equal to $1$ on $[0,2e]$ and $0$ above $3e$:
\begin{enumerate}
\item \emph{High-output part $(1-\zeta)F_m$:} Because the input $\Psi_u$ has spectral support in $[0,e]$ while the output lies above $2e$, the energy-transfer denominator is uniformly bounded away from zero. Solving the resulting Sylvester equation gives (SM~Sec.~3, Eq.~(6))
\begin{equation}
\label{eq:sylvester}
(1-\zeta)F_m = -\!\int_0^\infty e^{-zB}(1-\zeta)\,G_m\cdot V(P)e^{zH_\alpha(P)}\Psi_u\,dz,
\end{equation}
whose $a$-th radial derivative has band $L^2$ norm $\le C_a R_m^{1-a}$ uniformly in $u$, yielding rapid decay in $s<-dT_m$ and $O(R_m)$ control in the strip.
\item \emph{Low-output part $\zeta F_m$:} On $H_\alpha(P-rn)\le 3e$, replace $H_\alpha(P-rn)$ in the propagator by a smoothly capped operator $h(H_\alpha(P-rn))$ ($h(\lambda)=\lambda$ for $\lambda\le 3e$, $h(\lambda)=eh_1(\lambda/e)$ compactly supported). For small $e$, the capped generator $D(r)=r+h(H_\alpha(P-rn))$ obeys (SM~Sec.~3, Eq.~(7))
\begin{equation}
\label{eq:capped}
D'(r) \ge \tfrac{3}{4}, \qquad \|\partial_r^a h(H_\alpha(P-rn))\| \le C_{a,e}\;\;(a\ge 1),
\end{equation}
reflecting the positive radial speed separating low-energy photons from the subluminal electron without assuming any spectral smoothness of excited states. Almost-analytic extension of $D(r)$ and smooth band amplitudes $A(r)$ to $r-iy$ ($0\le y\le cR$) yields the noncommuting Fourier kernel estimate (SM~Sec.~3, Eq.~(8))
\begin{equation}
\label{eq:fourier_shift}
\big\|\big(e^{-iwD}A\big)^{\wedge}(z)\big\| \le C_N R\,[1+R(w+|z|)]^{-N}\|A\|_{\mathrm{nom}}
\end{equation}
for delay $w\ge0$ and Fourier displacement $z\le w/2$, where $R=R_m$ and $\|\partial_r^a A\|\le C_a R^{-a}\|A\|_{\mathrm{nom}}$ on a band of width $O(R)$.
\end{enumerate}

Applying~\eqref{eq:fourier_shift} in the Duhamel integral of~\eqref{eq:pullthrough}: emission delays $w\le 2S_m$ contribute at most $O(S_m R_m)=O(R_m^{-0.004})$ to the strip $s<S_m$, while longer delays $w>2S_m$ propagate out of the strip with rapid decay. Likewise, commuting $a_m$ through $f(H_\alpha)$ and choosing $u=u(\Psi)$ sufficiently large suppresses the initial term in each fixed band. The smooth input term costs $O_\Psi(R_m)$ on sufficiently small bands, giving the bounds simultaneously for all $m\ge 0$ (SM~Sec.~3, Eq.~(4))
\begin{equation}
\label{eq:incoming}
\|\one_{s<S_m}\widehat{F}_m\| \le C R_m^{-0.004}, \quad
\|\one_{s<-dT_m}\widehat{F}_m\| \le C_{M,d} R_m^M,
\end{equation}
as well as the time-dependent version $\|\one_{s<-dt}\widehat{F}_m\|\le C_N(1+R_mt)^{-N}$ for all $t\ge T_m$.

\subsection{Strip-Only Preparation Projections}
\label{sec:strip_proj}

Starting from $e^{-iuH_\alpha}\Psi$ (embedded in the smooth-copy space), we perform three preparation projections whose norm costs are completely independent of $u$ (SM~Sec.~3.1):
\begin{itemize}
\item Project the top copy onto its vacuum $\Omega_*$: since top-copy photons have energy $\ge R_0/2$, Chebyshev's inequality bounds the cost by $\sqrt{2(E_*+\delta)/R_0}$.
\item Multiply by a smooth cutoff of total radiation energy supported below a small constant and equal to $1$ near $0$: cost $O(\sqrt{E_*+\delta})$.
\item On the radial line dilation of each band $m\ge 0$, apply the commuting orthogonal projections onto at most $\lceil L_m\rceil$ photons in the near strip $s\le S_m$, leaving the distant region $s>S_m$ \emph{completely untouched}. By~\eqref{eq:incoming}, the joint norm cost is bounded by (SM~Sec.~3.1, Eq.~(9))
\begin{equation}
\label{eq:strip_cost}
C\!\left(\sum_{m\ge0}R_m^{0.04-0.008}\right)^{1/2}=O(R_0^{0.016}).
\end{equation}
\end{itemize}
Compressing back to the band intervals via second quantization of smooth contractions $f_m$ (equal to $1$ on $\supp b_m$) does not increase the error and produces a prepared radiation state $\xi$ (tensored with $\Omega_*$) whose weighted energy moments $\|(1+H_f)^l\xi\|$ are uniformly bounded and whose spectator momentum $q=P-P_\rad$ lies strictly inside the innermost working ball.

Crucially, before applying $f_m$, any removed photon variable $a_m(r)\xi$ decomposes cleanly into two pieces: its near-strip component ($s\le S_m$) has norm at most $C L_m^{1/2}=C R_m^{-0.02}$, while its distant component ($s>S_m$) has norm at most $C R_m^{-1/2}$ (from $N_m\le 4H_f/R_m$) and carries the oscillatory factor $e^{-irs}$. By factorial moment identities for orthogonal projections, these bounds multiply for any fixed number of removed variables, including repeated bands. A macroscopic number of already emitted photons may therefore reside in $s>S_m$ without ever obstructing our estimates.

\section{Static Smooth-Copy Fibers and Band Opening}
\label{sec:static}

For each scale index $j\ge 0$ (putting $R=R_j$), let $H_j(p)$ be the hard-band fiber Hamiltonian acting on the top copy and bands $m<j$ only, with ground-state energy $E_j(p)$, real normalized ground state $\psi_j(p)$, velocity operator $V_j(p)$, and group velocity $v_j(p)=\nabla E_j(p)$. Because the inductive spectral gap of~\cite{CFP2} [Theorem~III.1 (I1), pp.~10--11, and p.~15] is established for sharp infrared cutoffs, we transfer it to the smooth-copy operators $H_j(p)$ by form comparison (SM~Sec.~4).

First, for any auxiliary photons of energy $F$ and momentum $K$ on the small ball, an elementary variational recoil inequality gives $H_j(p-K)+F-E_j(p)\ge cF$ without invoking an eigenvector. Second, any auxiliary coupling supported in $r\lesssim R$ shifts the quadratic form by at most (SM~Sec.~4, Eq.~(10))
\begin{equation}
\label{eq:form_cmp}
Cg\,\big[H_j(p-K) + F - E_j(p) + R\big].
\end{equation}
Adding all omitted bands immediately yields $|E_j(p)-E_\alpha(p)|\le CR$. Adding only the missing copies above the sharp threshold $R/8$ compares $H_j(p)$ directly to the sharp-cutoff model plus decoupled multiplicities at energies $\ge R/8$, proving via~\eqref{eq:form_cmp} and min-max that $H_j(p)$ has a simple ground state $\psi_j(p)$ with spectral gap $c'R$ for small $g$.

Analytic contour differentiation on a complex momentum disk of radius $cR$ for sufficiently small $c>0$ gives $\|\partial^a\psi_j\|+\|\partial^a v_j\|\le C_a R^{-a}$ in local real gauges. To beat the naive $R^{-1}$ derivative loss, we combine this with the local $C^2$ regularity and bounded Hessian of the limiting dispersion $E_\alpha$ established by Fr\"ohlich and Pizzo~\cite{FP} [Eqs.~(I.6)--(I.9), pp.~3--4, and Theorem~III.3, p.~34]. Concavity of $E_j(p)-|p|^2/2$ and $|E_j-E_\alpha|\le CR$ at steps $p\pm\sqrt{R}\,n$ give $|v_j-v|\le C\sqrt{R}$ ($v=\nabla E_\alpha$), and centered differences of $v_j$ at step $h=R^{7/6}$ yield $\|\nabla v_j\|\le C R^{-2/3}$. Differentiating $(H_j-E_j)\psi_j=0$ twice then yields the exact velocity-fluctuation identity and derivative bound (SM~Sec.~4, Eq.~(11))
\begin{equation}
\label{eq:psi_deriv}
\begin{split}
\|(H_j-E_j)_\perp^{-1/2}(V_{j,i}-v_{j,i})\psi_j\|^2 &= \tfrac{1}{2}(1-\partial_i^2 E_j),\\
\|\partial_i\psi_j\| + \|V_j\partial_i\psi_j\| &\le C R^{-5/6}.
\end{split}
\end{equation}

For any subluminal velocity $w$, define the band-$m$ coherent displacement profile and its second-order energy shift
\begin{equation}
\label{eq:cm_dm}
\begin{aligned}
c_m(w;k)&=\frac{G_m(k)\cdot w}{r(1-n\cdot w)},\\
d_m(w)&=\int (G_m\cdot w)\,c_m(w)\,dr\,dn.
\end{aligned}
\end{equation}
Evaluating the product trial state $\psi_j(p)\otimes W(-c_j(v_j(p)))\Omega$ in $H_{j+1}(p)$ exactly diagonalizes the linearized new-band oscillator $H_{f,j}+v_j\cdot(\phi(G_j)-P_{f,j})$, leaving a residual dominated by $(V_j-v_j)\psi_j\cdot(\phi(G_j)-P_{f,j})W(-c_j)\Omega$. Bounding this residual in the dual norm of $(H_{j+1}-E_{j+1}+R)^{1/2}$ via~\eqref{eq:form_cmp}--\eqref{eq:psi_deriv} and replacing $v_j$ by $v$ produces the one-band opening estimates (SM~Sec.~4, Eq.~(12))
\begin{equation}
\label{eq:oneband}
\begin{split}
E_{j+1}(p) &= E_j(p) - d_j(v(p)) + O(R^{4/3}),\\
\big\|\psi_{j+1}(p) &- \psi_j(p)\otimes W(-c_j(v(p)))\Omega\big\| \le C R^{1/6}.
\end{split}
\end{equation}
Iterating~\eqref{eq:oneband} gives $E_j-\sum_{m\ge j}d_m(v)=E_\alpha+O(R^{4/3})$ (SM~Eq.~(13)), and comparing with the embedded sharp-cutoff ground state $\psi_\alpha^\sigma(p)$ for $\sigma\ll R$ gives, up to $O(R^{1/6})$ in norm (SM~Eq.~(14)),
\begin{equation}
\label{eq:sharp_cmp}
\psi_\alpha^\sigma(p) \approx \psi_j(p)\otimes W\!\big(-\one_{r>\sigma}(c_m(v(p)))_{m\ge j}\big)\Omega.
\end{equation}
Finally, iterative pull-through on $a_m(r)\psi_j(p)$ ($m<j$) shows that virtual photons in hard bands are localized near the electron: their radial component in $s>ct$ is rapid at scale $R$ for $t\ge T_j$, with polynomially bounded count and energy weights (SM~Sec.~4).

\section{Ordered Rotations and Two-List Normal Ordering}
\label{sec:rotations}

\subsection{Momentum-Conserving Shifts and Reference Orbit}
\label{sec:orbit}

On the radiation Fock space carrying all lower bands $m\ge 0$, denote $q=P-P_\rad$ and $F=H_\rad$. Let $w_m(q)$ be the mollification of $v$ at radius $R_m^{0.15}$ (smoothly extended outside the working ball with radial derivative of $r+E_j(q-rn)-d_{\ge j}(q-rn)$ bounded below by $2/3$). For each scale $j\ge 0$, let $l=l(j)$ be the first index satisfying $R_l\le R_j^{1.08}$, and define the effective dispersion
\begin{equation}
\label{eq:Dj}
D_j = F + E_j(q) - d_{\ge j}(q), \qquad d_{\ge j}(q) = \sum_{j\le m<l} d_m(w_m(q)),
\end{equation}
which satisfies $|D_j - F - E_\alpha(q)|\le C R^{1.08}$ on the working ball by~\eqref{eq:oneband} (SM~Sec.~5, Eq.~(15)).

We introduce ordered band rotations at fixed total momentum (SM Sec.~5, Eq.~(16)):
\begin{equation}
\label{eq:Um}
\begin{gathered}
B_m=\int a_m^*(k)c_m(w_m(q);k)\,dk-\mathrm{H.c.},\\
U_m=e^{B_m},\qquad U_{[a,b)}=U_{b-1}\cdots U_a.
\end{gathered}
\end{equation}
Here $c_m(w_m(q);k)$ acts \emph{before} $a_m^*(k)$ (and includes a smooth momentum guard confining $q$ inside the working ball by increments $10R_m^{0.15}$). Because $q=P-P_\rad$, each $U_m$ conserves total momentum $P$ exactly. On the $j$-th time block $T_j\le t\le T_{j+1}$ (with $0\le t\le T_1$ for $j=0$), the reference radiation orbit is (SM~Sec.~5, Eq.~(17))
\begin{equation}
\label{eq:etaj}
\eta_j(t) = U_{[j,l)}^* e^{-itD_j} U_{[0,l)}\xi.
\end{equation}

By Gronwall's inequality and $\sum\sqrt{R_m}<\infty$, all fixed energy weights $(1+F)^b$ remain uniformly bounded along~\eqref{eq:etaj} and its subproducts. Differentiating~\eqref{eq:Um} via Duhamel's formula gives (SM~Sec.~5.1, Eq.~(18))
\begin{equation}
\label{eq:Pderiv}
\big\|(1+F)^b\partial_P^a U_{[i,l)}(P)(1+F)^{-b-a}\big\| \le C_{a,b} R_l^{-0.65a},
\end{equation}
while $a$-fold commutators of $U_{[j,l)}$ with $q$ cost only $C_a R^{a/2}$ with the corresponding energy weights. This $q$-commutator bound yields rapid leakage bounds $C_a h^{-a} R^{a/2}$ between momentum sets separated by distance $h$, showing that the momentum guards in~\eqref{eq:Um} may be dropped in commutator estimates up to rapid error (SM~Sec.~5.1).

\subsection{Two-List Normal Ordering for Scaled Kernels}
\label{sec:twolist}

A central obstacle in estimating dynamical commutators on $\eta_j(t)$ is that a naive energy bound charges $N_m^{1/2}\lesssim R_m^{-1/2}$ per free field operator in band $m$---far too large to make block errors summable. The following estimate recovers almost the entire $R_m^{1/2}$ factor by combining the strip cap $L_m=R_m^{-0.04}$ with oscillatory integration of distant photons, \emph{without} any global bound on photon number (SM~Sec.~5.2, Eqs.~(19)--(20)).

\begin{proposition}[Local Field Estimate with Recoil]
\label{prop:twolist}
Consider a normally ordered fixed-degree $d$ monomial $\mathcal{M}=\int a^*(X)K(X,Y;q)a(Y)\,dX\,dY$ in creation and annihilation variables of bands $m_i\ge j$ (scales $r_i^0=R_{m_i}$), where $K$ may take values in the hard fiber space, has smooth interior radial supports, and satisfies the scaled kernel bounds (SM~Eq.~(19))
\begin{equation}
\label{eq:kernel_hyp}
\|\partial_r^{\mathbf a}K\|\le C_{\mathbf a}A\prod_{i=1}^d (r_i^0)^{-1/2-a_i},\qquad |\mathbf a|\ge0
\end{equation}
(including spectator shifts appearing upon squaring, with fixed polynomial $R^{-C}$ loss permitted on higher derivatives). Then on $\eta_j(t)$ in~\eqref{eq:etaj}, or on intermediate vectors with boundedly many traversals per band and at most one forward phase,
\begin{equation}
\label{eq:twolist_bound}
\|\mathcal{M}\,\eta_j(t)\| \le C_d A \prod_{i=1}^d (r_i^0)^{-0.02}.
\end{equation}
\end{proposition}

\emph{Mechanism of the two-list proof.}---We highlight why~\eqref{eq:twolist_bound} holds without finite total photon number (full details in SM~Sec.~5.2). Expand $\|\mathcal{M}\,\eta_j(t)\|^2$ and commute all annihilators past creators while tracking spectator momentum shifts in $K$. In any resulting term, split the creation lists as $X=(X_0,Z)$ and $X'=(X'_0,Z)$, where $Z$ denotes the variables contracted between the two monomials. Each contraction integrates two normalized band profiles to $O(1)$ and reduces the number of remaining variables. Crucially, the uncontracted variables form \emph{two independent annihilation lists}, $(Y,X'_0)$ acting on the ket $\eta_j(t)$ and $(Y',X_0)$ acting on the bra $\eta_j(t)$, sandwiching a shifted operator product of the two kernels (never an inner product of two input waves at a common unintegrated photon frequency):
\begin{equation}
\label{eq:twolist_struct}
\big\langle a(Y')a(X_0)\eta_j,\; \widetilde{K}(Y',X_0,Y,X'_0;q)\,a(Y)a(X'_0)\eta_j\big\rangle.
\end{equation}

Now pull every removed photon variable in $(Y,X'_0)$ and $(Y',X_0)$ back through the ordered rotations in~\eqref{eq:etaj}. Pulling $a_m(k)$ through a rotation either shifts its parameter $P\mapsto P-k$ homogeneously or creates at most one smooth $O(1)$ source insertion of $c_m$ per traversal of its own band. For each homogeneous variable reaching the prepared vector $\xi$, invoke the two-regime split of Sec.~\ref{sec:strip_proj}:
\begin{itemize}
\item On $s\le S_{m_i}$, the strip cap immediately charges at most $C(r_i^0)^{-0.02}$ per variable.
\item On $s>S_{m_i}$, expand in the radial Fourier variable $s$: the integrand carries $e^{-irs}$ and, if the variable traverses the forward propagator $e^{-itD_j}$, the diagonal phase $\exp(-it[r+E_j(q-rn)-d_{\ge j}(q-rn)])$ on its own side only (because the two lists are independent).
\end{itemize}
Integrating by parts in $r$ using the diagonal inverse (set $t=0$ here if there is no forward phase) $\{s+t[1-n\cdot\nabla(E_j-d_{\ge j})]\}^{-1}=O((s+t)^{-1})$ next to the free multiplier (differentiating neighboring operator amplitudes by the product rule without commuting them past the inverse) produces the rapid Fourier kernel $C_N\sqrt{r_i^0}(1+r_i^0(s+t))^{-N}$ up to fixed polynomial loss. Its $L^2(s>S_{m_i})$ norm beats every power of $r_i^0$. Applying Cauchy--Schwarz in the remaining variables with the factorial moment bounds of Sec.~\ref{sec:strip_proj} and taking square roots yields~\eqref{eq:twolist_bound}. In particular, $G_m$ contributes $A=O(R_m)$ (hence net field cost $O(R_m^{0.98})$), $c_m$ contributes $A=O(1)$, and $\partial_p\psi_j$ contributes~\eqref{eq:psi_deriv}.

By the same nonstationary-phase pull-through argument, for hard bands $m<j$ (and for $m=j$ immediately prior to applying $U_j^*$), the real radiation part of $a_m(k)\eta_j(t)$ localized in $s<t/3$ is rapid at scale $R$ (SM~Sec.~5.3): both the smooth source emitted before $e^{-itD_j}$ and the homogeneous component from $s'\ge -t/100$ propagate past $s=t/3$ at speed at least $2/3$, while $s'<-t/100$ is rapid by~\eqref{eq:incoming}.

\section{Dynamical Defect, Velocity Correction, and Scale Changes}
\label{sec:dynamics}

\subsection{Effective Radiation Dynamics and Recoil Commutators}
\label{sec:eff_dyn}

Before merging hard virtual and hard real photons, we separate the hard virtual Fock space (top copy and bands $m<j$) from all radiation variables ($m\ge 0$). Writing $A=\sum_{m\ge j}\phi(G_m)$ (including $g$) and $V_j(q)=q-P_\virt+\phi(G_{<j})$, the exact separated comparison Hamiltonian is (SM~Sec.~6, Eq.~(21))
\begin{equation}
\label{eq:Kj}
K_j = H_j(q) + F + V_j(q)\cdot A + \tfrac{1}{2}A^2,
\end{equation}
where $q=P-P_\rad$ retains the exact recoil of every radiation photon.

To differentiate $\eta_j(t)=U^* e^{-itD_j}U_{[0,l)}\xi$ ($U=U_{[j,l)}$), conjugate $D_j$ successively from the softest band $l-1$ back to $j$ via $e^{-B}Xe^B = X+\int_0^1 e^{-sB}[X,B]e^{sB}\,ds$ (SM~Sec.~6.1). The first-order commutator $[D_j,B_m]$ has creation kernel
\begin{equation}
c_m(w_m(q);k)\big\{r + E_j(q-k)-E_j(q)-d_{\ge j}(q-k)+d_{\ge j}(q)\big\},
\end{equation}
whose leading part is the linear coupling $Y_m = v_j(q)\cdot\phi(G_m)$, with the creation coefficient acting before creation and the adjoint in reverse order, up to a kernel error $O(R_m(R^{0.15}+R^{1/3}))$. Commuting these leading fields through the remaining rotations yields (SM~Sec.~6.1, Eq.~(23))
\begin{equation}
\label{eq:YmBn}
[Y_m,B_n] = 2\delta_{mn}d_m(w_m(q)) + \mathcal{E}_{mn}.
\end{equation}
Because the commutator of constant-coefficient fields is purely scalar, every normally ordered quadratic term in $\mathcal{E}_{mn}$ is a momentum-shifted coefficient difference of size $O(R_m R(R^{-2/3}+R^{-0.162}))$. Crucially, in the same-band integral the leading scalar $2d_m(w_m)$ is integrated with weight $1-s$ over $s\in[0,1]$, producing $+d_m(w_m)$ and \emph{exactly canceling} the subtraction $-d_{\ge j}(q)$ in $D_j$. Applying Proposition~\ref{prop:twolist} to the $O((1+|\log R|)^3)$ retained-band error integrals and summing the omitted soft tail $m\ge l$ ($O(R_l^{0.98})=O(R^{1.0584})$) gives the first bound below. For the second, moving $A$ past the outer partial rotations costs $O(R^{0.79})$ against one extra energy weight: for each retained $n$, the shifted quadratic term costs $\sum_{m\ge j}CR_m^{3/2}R_n^{-0.65}\le CR^{0.798}$. The retained error before this commutation is $O(R^{1.11})$; on the polynomial and on the omitted tail the additional field gains $R^{0.98}$. This gives the effective equation (SM~Sec.~6.1, Eq.~(22))
\begin{equation}
\label{eq:eta_eq}
\begin{split}
i\partial_t\eta_j &= \big(F + E_j(q) + v_j(q)\cdot A\big)\eta_j + \rho,\\
\|\rho\| &\le C R^{1.05}, \qquad \|A\rho\| \le C R^{1.89}.
\end{split}
\end{equation}

\subsection{The Transverse Velocity-Derivative Correction}
\label{sec:vel_corr}

Consider the adiabatic ansatz $\psi_j(q)\eta_j(t)$: substituting it into $(K_j-i\partial_t)$ cancels $v_j(q)\cdot A$ via~\eqref{eq:eta_eq}, but leaves the genuine quantum velocity fluctuation
\begin{equation}
\big(V_j(q) - v_j(q)\big)\psi_j(q)\cdot A\eta_j(t),
\end{equation}
whose norm is $O(R^{0.98})$, a bound too large to sum over blocks of duration $T_{j+1}-T_j\asymp R^{-1.01}$.

To eliminate this first-order defect, we add the exact momentum-derivative bundle corrector (SM~Sec.~6.2, Eq.~(24)):
\begin{equation}
\label{eq:Xj}
X_j(t) = \psi_j(q)\eta_j(t) + \sum_{i=1}^3 (\partial_i\psi_j)(q)\,A_i\eta_j(t).
\end{equation}
By~\eqref{eq:psi_deriv} and Proposition~\ref{prop:twolist}, the corrector has small norm $O(R^{0.98-5/6})=O(R^{11/75})$. Because $\partial_i\psi_j$ solves the exact inhomogeneous identity $(H_j-E_j)\partial_i\psi_j = -(V_{j,i}-v_{j,i})\psi_j$, the action of $H_j-E_j$ on the second term of~\eqref{eq:Xj} cancels this velocity fluctuation. The remaining terms in $(K_j-i\partial_t)X_j$ are
\begin{align}
\label{eq:defect_terms}
&V_j\cdot[A,\psi_j]\eta_j + \tfrac{1}{2}A^2\psi_j\eta_j - \psi_j\rho \nonumber\\
&\quad +\sum_{i=1}^3 \Big\{(\partial_i\psi_j)[E_j+F,A_i]\eta_j
 - (\partial_i\psi_j)A_i(v_j\cdot A)\eta_j \nonumber\\
&\quad - (\partial_i\psi_j)A_i\rho
 + (V_j\cdot A+\tfrac{1}{2}A^2)(\partial_i\psi_j)A_i\eta_j\Big\}.
\end{align}
Bounding the three terms on the first line by $CR^{1.98-5/6}$, $CR^{1.96}$, and $CR^{1.05}$, and the corrector remainders by $CR^{-5/6}(R^{1.98}+R^{1.96}+R^{1.89}+R^{2.94})$ via~\eqref{eq:psi_deriv}, \eqref{eq:twolist_bound}, and~\eqref{eq:eta_eq} (note no derivative of $\rho$ is ever taken), we obtain the summable dynamical defect (SM~Sec.~6.2, Eq.~(25))
\begin{equation}
\label{eq:defect}
\|(K_j - i\partial_t)X_j(t)\| \le C R^{1.04}, \qquad t\in I_j.
\end{equation}
Integrated over $I_j=[T_j,T_{j+1}]$ (with $I_0=[0,T_1]$) of length $O(R^{-1.01})$, the error is $O(R^{0.03})$---geometrically summable across all dyadic scales $j\ge 0$.

\subsection{Contracting Fock Identification and Scale Jumps}
\label{sec:merge}

To merge the separated hard virtual and hard real copies ($m<j$) back into the single physical copy space governed by $H^b$, fix smooth real cutoffs $\theta_0,\theta_1$ of $s/t$ with $\theta_0^2+\theta_1^2=1$, $\theta_0=1$ on $s/t\le 1/10$, $\theta_1\ge0$, and $\theta_0=0$ on $s/t\ge 1/4$. Letting $Q$ denote zero extension from a band to the radial line, define the one-body row contraction
\begin{equation}
\label{eq:row}
J_t = \big(Q^*\theta_0(s/t)Q,\; Q^*\theta_1(s/t)Q\big),
\end{equation}
and let $M_j(t)=\Gamma(J_t)$ act on the virtual and real copies of all hard bands $m<j$ (and as the identity on the top copy and soft bands $m\ge j$). Because $J_t$ is a contraction independent of $P$ in total-momentum fibers, $M_j(t)$ is a contraction that avoids unbounded creation-polynomial products (compare the inverse identification in Ref.~\cite{DRGK}).

Because hard virtual photons in $\psi_j,\partial_i\psi_j$ are rapidly negligible for $s>t/10$ (Sec.~\ref{sec:static}) while hard real photons in $\eta_j(t)$ are rapidly negligible for $s<t/3$ (Sec.~\ref{sec:twolist}), the transition zone $1/10\le s/t\le 1/4$ where $\partial_t\theta_i$ and $[r,\theta_i]$ live is rapidly empty. Commuting $H^b$ and $\partial_t$ through $M_j(t)$ using $\Gamma(J)a^*(f)=a^*(Jf)\Gamma(J)$ and $a(f)\Gamma(J)=\Gamma(J)a(J^*f)$ gives, for any needed fixed $N$ (SM~Sec.~7, Eq.~(26)),
\begin{equation}
\label{eq:intertwine}
\|(\partial_t M_j)X_j\| + \|(H^b M_j - M_j K_j)X_j\| \le C_N R^N.
\end{equation}

At the transition time $t=T_{j+1}$, band $j$ moves from the unsplit soft sector into the split hard sector (SM~Sec.~8). Set $z=U_{[j+1,l)}^*e^{-itD_j}U_{[0,l)}\xi$ so that $\eta_j=U_j^* z$. Updating the dispersion $D_j\to D_{j+1}$ via~\eqref{eq:Dj} and passing the newly included rotations down to $l(j+1)$ across $e^{-itD_{j+1}}$ costs $O(tR^{1.08}+tR_l^{0.98})=O(R^{0.04})$, giving $\|z-\eta_{j+1}\|\le CR^{0.04}$, while discarding the two velocity correctors in~\eqref{eq:Xj} costs $O(R^{0.98-5/6})$.

The essential non-adiabatic step is the \emph{single-shell recombination} for the newly opened band $j$: denoting its one-band row by $M^{(j)}$, we prove (SM~Sec.~8, Eq.~(27))
\begin{equation}
\label{eq:recombine}
\big\|\psi_j(q)U_j^* z - M^{(j)}\!\big\{\psi_j(q)\otimes W(-c_j(v(q)))\Omega\,z\big\}\big\| \le C R^{0.10}.
\end{equation}
To verify~\eqref{eq:recombine}, commute $\psi_j(q)$ past $U_j^*$ at cost $O(R^{1-5/6-0.02})$, replace $v$ by the guarded $w_j$ at cost $O(R^{0.15})$, and interpolate the displacement by $-ac_j$ ($a\in[0,1]$). At $a=0$ the merge matches $\psi_j z$ up to rapid error since real band-$j$ photons lie in $s>t/3$; along $a\in[0,1]$, commuting the smooth velocity coefficient past $M^{(j)}$ (via Fourier translation shifts $|y|\le t/100$ and tail integration) turns the constant-real-momentum Weyl differential equation into the exact generator $-B_j$ up to $O(R^{1-0.15-1/2})=O(R^{0.35})$ plus rapid error.

Applying the contraction $M_j(T_{j+1})$ (which acts on disjoint bands $m<j$ and commutes with $M^{(j)}$) to~\eqref{eq:recombine} and invoking the static one-band overlap~\eqref{eq:oneband} yields summable block jumps (SM~Sec.~8, Eq.~(28))
\begin{equation}
\label{eq:jumps}
\big\|M_j X_j(T_{j+1}) - M_{j+1}X_{j+1}(T_{j+1})\big\| \le C R^{0.04}.
\end{equation}
Combining~\eqref{eq:defect}, \eqref{eq:intertwine}, and~\eqref{eq:jumps} proves that the Heisenberg-picture trajectory $e^{itH^b}M_{j(t)}X_{j(t)}(t)$ converges in norm as $t\to\infty$ to a limit $Y$ satisfying (SM~Sec.~8, Eq.~(29))
\begin{equation}
\label{eq:Ybound}
\begin{aligned}
\|Y-\Omega_*\otimes\xi\|&\le C\!\left(\sum_{j\ge0}R_j^{0.03}+R_0^{0.98-5/6}\right)\\
&\quad+\sup_q\|\psi_0(q)-\Omega_*\|.
\end{aligned}
\end{equation}
since at $t=0$ the ordered rotations in~\eqref{eq:etaj} cancel identically. At fixed $R_0$, the final term $\sup_q\|\psi_0(q)-\Omega_*\|$ tends to $0$ as $g\to 0$ by isolated-eigenvalue perturbation at the top-band gap.

\section{Channel Identification, Prescribed Phase, and Low-Speed Refinement}
\label{sec:ident}

It remains to show that the physical projection of the norm limit $Y$ belongs to $\SSS_+$. This requires passing from the momentum-conserving rotations $U_{[0,l)}$ to laboratory Weyl operators, recovering the exact prescribed CFP phase and simultaneous cutoff removal, and handling packets whose momentum supports approach $P=0$ at fixed coupling.

\subsection{Relative Cloud Limit and Fixed Dense Data}
\label{sec:rel_limit}

Re-express the radiation space in laboratory variables $(p,K_\rad)$ via $P=p+K_\rad$ (so $q$ becomes the multiplication variable $p$), and define the fiberwise laboratory coherent shift $\LL_l$ acting at electron momentum $p$ as $W((c_m(v(p)))_{0\le m<l})$. Although neither $\LL_l$ nor $U_{[0,l)}$ converges individually as $l\to\infty$, their \emph{relative} rotation converges strongly in the laboratory radiation norm (SM~Sec.~9.1, Eq.~(30)):
\begin{equation}
\label{eq:rel_lim}
\LL_l^* U_{[0,l)}\xi \longrightarrow \zeta.
\end{equation}
Indeed, on smooth finite-band data, once $m$ exceeds the last occupied band, $U_m$ differs from the laboratory displacement only by its $R_m^{0.15}$ mollification error and a one-photon electron-momentum shift $-k$, which costs $O(R_m(1+R_m^{-0.65}))$ via~\eqref{eq:Pderiv}; both are geometrically summable, and density extends~\eqref{eq:rel_lim} to $\xi$.

By~\eqref{eq:Dj}, \eqref{eq:Xj}, and~\eqref{eq:rel_lim}, the limit $Y$ agrees with the asymptote of $e^{itH^b}$ applied to (SM~Sec.~9.1, Eq.~(31))
\begin{equation}
\label{eq:contraction_form}
M_j(t)\,\psi_j(q)\,U_{[j,l)}^* e^{-it(F+E_\alpha(q))}\LL_l\zeta.
\end{equation}
Every map acting on $\zeta$ in~\eqref{eq:contraction_form} is a contraction. We may therefore verify vanishing distance to $\SSS_+$ (after $e^{itH^b}$ and physical projection) on a \emph{dense set of fixed, time-independent data $\zeta$}.

\subsection{Weyl Reordering, Prescribed Phase, and Simultaneous Limit}
\label{sec:phase}

Fix $0<\kappa<R_0/8$, and write $C_l^\kappa(w)=(\one_{r<\kappa}c_m(w))_{0\le m<l}$. Take any smooth radiation test function $f$ supported away from $r=0$ in finitely many lower bands (projecting to a smooth transverse physical test function), and any $h\in C_c^\infty$ supported strictly inside the punctured momentum ball $0<|p|<r_*$, with $r_*<1/3$ the radius of the small ball used for the prepared electron.

The CFP scalar phase $\gamma_{\sigma,t}(a,b)$ of~\cite{CFP1} [Eq.~(III.27)] converges uniformly on the compact subluminal ball to a smooth limit $\gamma_\infty(a,b)$ with error $O(t^{-(1-\theta)}+t\sigma)$ (SM~Sec.~9.2). Define the real-virtual Weyl commutation angle (SM~Sec.~9.2, Eq.~(32))
\begin{equation}
\label{eq:theta_phase}
\vartheta(a) = -\pi g^2 \sum_{\lambda=1}^2 \int_{S^2}
\frac{|\varepsilon_\lambda(n)\cdot a|^2}{(1-n\cdot a)^2}\,dn.
\end{equation}
Choose our dense spanning family of fixed vectors $\zeta$ so that for all sufficiently large $l$ (SM~Sec.~9.2, Eq.~(33))
\begin{equation}
\label{eq:dense_zeta}
\begin{aligned}
(\LL_l\zeta)(p) &= h(p)\,e^{i\gamma_\infty(v(p),v(p))-i\vartheta(v(p))}\\
&\quad\times W(f)W(C_l^\kappa(v(p)))\Omega.
\end{aligned}
\end{equation}
Since the part below $\supp f$ cancels upon applying $\LL_l^*$ and the part above $\kappa$ is fixed in $L^2$, each such $\zeta$ is independent of $l$. As $(f,h)$ vary, these vectors span a dense subspace of the working momentum ball; omitting $p=0$ removes only a null set.

Introduce CFP momentum cubes $\Gamma_i(t)$ of side length $\asymp t^{-\epsilon}$ centered at $p_i$ with cell velocities $a_i=\nabla E_\alpha^\sigma(p_i)$ and simultaneous cutoff $\sigma=t^{-\beta}$, choosing $\epsilon>0$ sufficiently small---in particular $3\epsilon<\min(0.004,(1-\theta)/2)$---and $\beta$ sufficiently large, using the exponent freedom of~\cite{CFP1} [Secs.~IV--V, pp.~42, 44, 48]. On each cell, discretize~\eqref{eq:dense_zeta} to (SM~Eq.~(34))
\begin{equation}
\label{eq:disc_zeta}
h_i(p)\,e^{i\gamma_\infty(a_i,v(p))-i\vartheta(a_i)}\,
W(f)W(C_l^\kappa(a_i))\Omega
\end{equation}
at total norm cost $O((t^{-\epsilon}+\sqrt{\sigma})\sqrt{1+|\log R|})$ (smoothing the cell indicators inward on layers of width $R^{0.12}$ and restoring them at the end).

Four steps now convert~\eqref{eq:contraction_form} on~\eqref{eq:disc_zeta} into the exact CFP packet~\eqref{eq:CFPpacket}--\eqref{eq:CFPfiber} (SM~Secs.~9.3--9.4):

\emph{1. Freezing the soft inverse without cell-count loss.}---Replacing $U_{[j,l)}^*$ by the fiber Weyl displacement $W(-(c_m(a_i))_{j\le m<l})$ yields a per-cell error $C(1+|\log R|)^C(t^{-\epsilon}+R^{0.15}+\sqrt{\sigma})\|h_i\|$. Summing in $\ell^1$ over $O(t^{3\epsilon})$ cells would diverge; instead, the iterated $q$-commutator leakage bound of Sec.~\ref{sec:orbit} confines both exact and frozen rotations to the cell enlarged by one mesh width. Bounded overlap of enlarged cubes permits \emph{square summation} ($\ell^2$) before applying $\psi_j$ and $M_j$, sending the total error to zero.

\emph{2. Weyl exchange and cancellation of $\vartheta(a_i)$.}---Passing to mixed coordinates $(x,k)$, the hard packet before displacements has exterior norm $O(R^{0.15})$ outside $|x|<t/2$ by stationary phase ($x/t-v(p)$). On the soft bands $j\le m<l$ (which lie below $\kappa$ and $\supp f$), commuting the virtual displacement $W(-c)$ past the freely evolved real displacement $W(c_{t,x})$ ($c=(c_m(a_i))_{j\le m<l}$) produces (SM~Sec.~9.3, Eq.~(35))
\begin{equation}
\label{eq:weyl_exch}
W(-c)W(c_{t,x})\Omega = e^{2i\operatorname{Im}\langle c,c_{t,x}\rangle}\,W(c_{t,x})W(-c)\Omega
\end{equation}
(with inner product linear in the second argument). Uniformly on $|x|<t/2$, the radial Dirichlet sine integral
\begin{equation}
\int_0^\infty \frac{\sin[(t-n\cdot x)r]}{r}\,dr = \frac{\pi}{2}
\end{equation}
evaluates the phase angle $2\operatorname{Im}\langle c,c_{t,x}\rangle$ to $\vartheta(a_i)+O((tR)^{-1}+tR_l)$, canceling the limiting phase $-\vartheta(a_i)$ in~\eqref{eq:disc_zeta} (cf.\ the factor-order and scalar-phase checks in~\cite{D}). Next, extending the opposite soft profiles in the omitted copies $m\ge l$ down to the sharp cutoff $\sigma=t^{-\beta}$ alters the vacuum by only $O(tR_l)$---independent of $\log\sigma$ because $|e^{ik\cdot x-irt}-1|^2/r$ is integrable at $r=0$ (cf.~\cite{BDG}). Restoring the virtual velocity from $a_i$ back to $v(p)$ is again summed in $\ell^2$ before merging by bounded overlap with respect to $P-K_{\mathrm{hard\,real}}$.

\emph{3. Hard merge and sharp-cutoff restoration.}---On $|x|<t/2$, the hard real coherent profiles ($m<j$) lie in $s>t/4$ up to $O((tR)^{-N})$ from smooth bands and $O(t^{-1/2})$ from the fixed cutoff $\kappa$. Commuting the real Weyl paths through $M_j$ (pointwise in $x$) merges the hard copies into ordinary Weyl action on a single Fock space, with vanishing total error. Replacing the virtual product by the embedded sharp-cutoff ground vector $\psi_\alpha^\sigma(p)$ via~\eqref{eq:sharp_cmp} costs $O(t^{3\epsilon/2}R^{1/6})$; replacing $E_\alpha\to E_\alpha^\sigma$ costs $O(t\sigma)$ per cell; and restoring the exact CFP phase $\gamma_{\sigma,t}(a_i,\nabla E_\alpha^\sigma(p))$ of~\cite{CFP1} [Eq.~(III.27)] costs $O(t^{-(1-\theta)}+t\sigma+\sqrt{\sigma})$.

\emph{4. Projection onto the physical space.}---Since $b_*=0$ below $\kappa$, the real cloud profile $C^\kappa_\sigma(a_i)$ is exactly the embedded CFP profile~\eqref{eq:Cprof}. Projecting onto the auxiliary vacuum multiplies $W(f_{t,x})$ by the nonzero scalar $e^{-\|f_\perp\|^2/2}$ and leaves the physical Weyl operator of the projected smooth transverse test function. We thus recover precisely the CFP family~\eqref{eq:CFPpacket}--\eqref{eq:CFPfiber} in the simultaneous limit $t\to\infty$, $\sigma=t^{-\beta}$ (up to a nonzero scalar and possible global sign).

\subsection{Punctured-Ball Supports and Low-Speed Packets at Fixed Coupling}
\label{sec:lowspeed}

Main Assumption~III.1(3) of Ref.~\cite{CFP1} excludes a coupling-dependent ball $B_{r_\alpha}$ around $P=0$. The dense data~\eqref{eq:dense_zeta} require compact momentum supports $K$ arbitrarily close to zero at fixed coupling.

We use the local lower-speed condition as follows (SM Sec.~9.2):
\begin{enumerate}
\item Fix the coupling $\alpha\in(0,\alpha_0)$ first, inside the regime where the radial curvature bounds of~\cite{FP} and the spectral and recoil estimates of~\cite{CFP1,CFP2} hold on the whole smaller working ball.
\item Given any compact packet support $K$ inside the punctured ball $\{0<|p|<r_*\}$, choose a slightly larger compact neighborhood $K'\supset K$ still contained in that punctured ball (bounded away from $0$).
\item Positive radial curvature of $E_\alpha$~\cite{FP} [Theorem~III.3] implies strict positivity of the limiting speed on $K'$: $\inf_{K'}|v|>0$.
\item Combining the $O(\sigma)$ energy comparison $|E_\alpha^\sigma-E_\alpha|\le C\sigma$ with one-sided secants at step $\sqrt{\sigma}$---using semiconcavity of $E_\alpha^\sigma$ and the bounded Hessian of $E_\alpha$~\cite{FP}---yields the uniform slope bound
\begin{equation}
\label{eq:unif_slope}
\big\|\nabla E_\alpha^\sigma - v\big\|_{L^\infty(K')} \le C\sqrt{\sigma}.
\end{equation}
Hence both $K$ and all cell centers $p_i$ satisfy the lower-speed condition~\cite{CFP1} [Eq.~(III.15)] with a fixed packet-dependent minimum speed $\nu_{\min}(K)>0$ for all sufficiently large times $t$, without shrinking $\alpha$. This realizes the local replacement explicitly contemplated in~\cite{CFP1} immediately after Eq.~(III.15).
\item In the estimate where the lower speed enters---\cite{CFP1} [Appendix~A.2, Eq.~(A.5)]---one integrates first in $r$ on the high-frequency part. The endpoint amplitudes carry the smooth angular denominator $s-n\cdot x\gtrsim s$, so the subsequent angular integral over $n\in S^2$ gains a factor $1/(r|x|)$ on the velocity shell $\nu_{\min}(K)s\le |x|\le \nu_{\max}s$. This reproduces the bound $C_K t^\theta/s^2$ and preserves all time-power exponents in~\cite{CFP1} [Eq.~(III.44), Secs.~IV--V, and Eq.~(VI.15)].
\end{enumerate}

Admissible small mesh exponents $\epsilon$ and large cutoff exponents $\beta$ are then chosen from the time-power inequalities (or packetwise for the range claim). Crucially, although the constant $C_K$ may grow as $K$ approaches the origin, it enters \emph{only} the pointwise identification of the fixed dense packet with $\SSS_+$, and \emph{never} the uniform distance bound~\eqref{eq:dist_final} below. Together with density of~\eqref{eq:dense_zeta} and contraction of~\eqref{eq:contraction_form}, this places the physical projection of $Y$ inside $\SSS_+$.

\section{Uniform Distance Bound, State-Wise Diagnostic, and Discussion}
\label{sec:conclusion}

\subsection{Closing the Proof of Theorem~\ref{thm:main}}
\label{sec:closing}

Combining the preparation costs of Sec.~\ref{sec:strip_proj} (top-band vacuum projection, smooth radiation-energy cutoff, and strip-occupation cap~\eqref{eq:strip_cost}) with the norm-limit error~\eqref{eq:Ybound} and the fact that the physical projection of $Y$ lies in $\SSS_+$, we obtain for every unit vector $\Psi$ in our dense subset of $Q_\delta\HH$ and its sufficiently late preparation time $u=u(\Psi)$ (SM~Sec.~10, Eq.~(36)):
\begin{equation}
\label{eq:dist_final}
\begin{split}
\dist(e^{-iuH_\alpha}\Psi,\SSS_+)
&\le C\big(R_0^{0.016} + R_0^{0.03} + R_0^{0.98-5/6}\big) \\
&\quad + C\sqrt{\frac{E_*+\delta}{R_0}} + \sup_q\|\psi_0(q)-\Omega_*\|.
\end{split}
\end{equation}
Only finitely many incoming tail orders from~\eqref{eq:incoming} are needed to preserve positive margins in every exponent, and $u(\Psi)$ does not appear on the right-hand side of~\eqref{eq:dist_final}. Following the scale hierarchy~\eqref{eq:hierarchy}: first choose $R_0>0$ small so the first term is $<1/8$; next fix $\alpha_0>0$ small so that for $0<\alpha<\alpha_0$ both $C\sqrt{E_*/R_0}$ (since $E_*\le C\alpha$) and $\sup_q\|\psi_0(q)-\Omega_*\|$ are $<1/8$; finally choose $\delta=\delta(\alpha)>0$ small so that $C\sqrt{\delta/R_0}<1/8$. The right-hand side of~\eqref{eq:dist_final} is then strictly less than $1/2$, verifying~\eqref{eq:dist_target} and establishing $Q_\delta\HH=\overline{Q_\delta\SSS_+}$.

For the incoming channels, let $\Theta$ be the spinless time-reversal antiunitary: complex conjugation on $L^2(\R^3_x)$, photon momentum reversal $k\mapsto -k$, and the transverse antiunitary sending $A(x)\mapsto -A(x)$ (incorporating the real basis change between $\varepsilon_\lambda(k)$ and $\varepsilon_\lambda(-k)$). Then $\Theta V\Theta^{-1}=-V$, $\Theta H_\alpha\Theta^{-1}=H_\alpha$, $\Theta e^{-itH_\alpha}\Theta^{-1}=e^{itH_\alpha}$, and $\Theta\SSS_+=\SSS_-$. Hence $Q_\delta\HH=\overline{Q_\delta\SSS_-}$ on the exact same energy window, completing the proof of Theorem~\ref{thm:main}.

\subsection{Independent State-Wise Two-Cloud Diagnostic}
\label{sec:diagnostic}

Once completeness is established, it is physically natural to ask whether stripping both the virtual and outgoing coherent clouds leaves a tight residual photon-number distribution throughout $Q_\delta\HH$. In SM~Sec.~11, we verify this directly via a single position-controlled unitary that requires no separation of momentum components beforehand. Fix $\kappa_0>0$ and let $u(x/t)$ be a bounded Lipschitz, strictly subluminal clipping equal to $x/t$ on the velocity region of interest. In mixed $(x,k)$ coordinates, define (SM~Sec.~11, Eq.~(37))
\begin{equation}
\label{eq:Bt}
\BB_t(x) = W\big(C_{\sigma,1}(u(x/t))\big)\,W\big(-(C_{\sigma,\kappa_0}(u(x/t)))_{t,x}\big),
\end{equation}
where $C_{a,b}$ is the single-copy profile~\eqref{eq:Cprof} on $a<r<b$ and $\sigma=t^{-\beta}$ uses the admissible CFP exponent of Sec.~\ref{sec:phase}.

Independent of the dynamical defect~\eqref{eq:defect}, stationary phase localizes each CFP cell packet before real Weyl multiplication into the velocity tube $|x/t-a_i|<Ct^{-\epsilon}$, and the lower Hessian bound of~\cite{FP} ensures bounded overlap of distinct tubes. Freezing $u(x/t)\to a_i$ on each tube cancels the outgoing cloud up to a bounded-norm remainder between $\kappa$ and $\kappa_0$, while the virtual displacement $W(C_{\sigma,1}(\nabla E_\alpha^\sigma(p)))$ produces the dressed fiber vectors $\Phi_p^\sigma$ of~\cite{CFP1} [Eqs.~(III.10)--(III.14), (III.18)], which form a relatively compact family as $\sigma\downarrow 0$ and therefore have uniformly vanishing number tails. Bounded overlap and unitarity extend this property to superpositions with separated velocity supports, space-time translates, and norm closures. Since~\eqref{eq:dist_final} exhausts $Q_\delta\HH$ using one fixed choice of parameters $(\kappa,\epsilon,\beta)$, every state $\Psi\in Q_\delta\HH$ obeys the tight residual number law (SM~Sec.~11, Eq.~(38))
\begin{equation}
\label{eq:tight_law}
\lim_{M\to\infty}\limsup_{t\to\infty}\big\|\one_{N>M}\BB_t e^{-itH_\alpha}\Psi\big\| = 0.
\end{equation}
This is a statement for each fixed state. The range argument extends it from the packets to the window. The moving-frequency example of Sec.~\ref{sec:obstruction} shows why the count law by itself does not give the range argument.

\subsection{Concluding Remarks}
\label{sec:outlook}

With recoil retained, a coherent shift cancels the mean current but leaves its quantum fluctuation on the hard ground vector. The derivative in Eq.~\eqref{eq:Xj} cancels that term. Together with the radial occupation estimate, this yields the summable errors $O(R^{0.03})$ within a block and $O(R^{0.04})$ at a change of scale. The resulting window contains states with arbitrarily many soft photons.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820338/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820338}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}


\begin{thebibliography}{99}

\bibitem{HH}
D. Hasler and I. Herbst,
\emph{Absence of Ground States for a Class of Translation Invariant Models of Non-relativistic QED},
\href{https://arxiv.org/pdf/math-ph/0702096v1}{arXiv:math-ph/0702096v1}
(Abstract and Introduction).

\bibitem{HS}
D. Hasler and O. Siebert,
\emph{Ground States for Infrared Renormalized Translation-Invariant Non-Relativistic QED},
\href{https://arxiv.org/pdf/2207.09559v1}{arXiv:2207.09559v1}
(Theorems~3.1, 3.4, and~3.5, pp.~9--10; Sec.~8).

\bibitem{CFP1}
T. Chen, J. Fr\"ohlich, and A. Pizzo,
\emph{Infraparticle Scattering States in Non-Relativistic QED: I. The Bloch-Nordsieck Paradigm},
\href{https://arxiv.org/pdf/0709.2493v2}{arXiv:0709.2493v2}
(Theorems III.1--III.2, Main Assumption III.1, Eqs.~(III.10)--(III.18), (III.25)--(III.30), (III.44), Secs.~IV--V, Eqs.~(VI.11)--(VI.17), Appendix~A.2).

\bibitem{CFP2}
T. Chen, J. Fr\"ohlich, and A. Pizzo,
\emph{Infraparticle Scattering States in Non-Relativistic QED: II. Mass Shell Properties},
\href{https://arxiv.org/pdf/0709.2812v3}{arXiv:0709.2812v3}
(Theorem~III.1~(I1), pp.~10--11; inductive shell gap, p.~15).

\bibitem{FP}
J. Fr\"ohlich and A. Pizzo,
\emph{Renormalized Electron Mass in Nonrelativistic QED},
\href{https://arxiv.org/pdf/0908.1858v1}{arXiv:0908.1858v1}
(Eqs.~(I.6)--(I.9), pp.~3--4; Theorem~III.3, p.~34).

\bibitem{GZ}
M. Griesemer and H. Zenk,
\emph{Asymptotic Electromagnetic Fields in Non-relativistic QED: the Problem of Existence Revisited},
\href{https://arxiv.org/pdf/0809.1531v1}{arXiv:0809.1531v1}
(Theorem~1.1 and Eqs.~(1.6)--(1.7), p.~3).

\bibitem{BDG}
V. Beaud, W. Dybalski, and G. M. Graf,
\emph{Infraparticle states in the massless Nelson model: revisited},
\href{https://arxiv.org/pdf/2105.05723}{arXiv:2105.05723}
(Theorem~1.1 and Eqs.~(1.6)--(1.9), p.~3).

\bibitem{D}
W. Dybalski,
\emph{From Faddeev-Kulish to LSZ. Towards a non-perturbative description of colliding electrons},
\href{https://arxiv.org/pdf/1706.09057v1}{arXiv:1706.09057v1}
(Sec.~6, Eqs.~(6.9)--(6.14), p.~10).

\bibitem{FGS}
J. Fr\"ohlich, M. Griesemer, and B. Schlein,
\emph{Asymptotic Completeness for Compton Scattering},
\href{https://arxiv.org/pdf/math-ph/0111032v3}{arXiv:math-ph/0111032v3}
(Sec.~9, Lemma~29, Theorem~30, and Sec.~10, pp.~48--49).

\bibitem{DRGK}
W. De Roeck, M. Griesemer, and A. Kupiainen,
\emph{Asymptotic completeness for the massless spin-boson model},
\href{https://arxiv.org/pdf/1301.2357v1}{arXiv:1301.2357v1}
(Theorems~2.5--2.6, p.~8; Propositions~5.1--5.2 and Eqs.~(5.13)--(5.14), p.~14).

\bibitem{GK}
M. Griesemer and V. Ku{\ss}maul,
\emph{On Rayleigh scattering in the massless Nelson model},
\href{https://doi.org/10.1007/s00023-026-01776-y}{DOI~10.1007/s00023-026-01776-y},
\href{https://arxiv.org/pdf/2512.21307v2}{arXiv:2512.21307v2} (10 January 2026)
(Theorem~1.1 and Eq.~(3), p.~3; Theorem~5.1, p.~17).

\bibitem{G}
P. Germain,
\emph{Finite energy scattering for the Lorentz-Maxwell equation},
\href{https://arxiv.org/pdf/0806.4153v1}{arXiv:0806.4153v1}
(Theorem~2.1, Eqs.~(8)--(12), and Proposition~2.5, p.~10).

\bibitem{SM}
See Supplemental Material, Secs.~1--3 for the extraction problem and preparation, Secs.~4--8 for the fiber estimates, recoil and contracting identification, Secs.~9--10 for channel matching and the range argument, and Sec.~11 for the state-wise photon-count law.

\bibitem{TorchbearerWen2026}
J. Wen, M. Liu, and C.-K. Duan, Autonomous theoretical research with persistent memory and blinded verification, Zenodo v1.1.0 (2026), \href{https://doi.org/10.5281/zenodo.25660333}{DOI 10.5281/zenodo.25660333}.

\end{thebibliography}
\end{document}